\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[margin=31mm,top=31mm,bottom=32mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,58,92}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdfauthor={G\'abor Elek and \'Ad\'am Tim\'ar},pdftitle={Uniform Borel Amenability Implies Borel Hyperfiniteness}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\e}{\varepsilon}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathcal E}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle_w}
\newcommand{\av}{\overline}
\newcommand{\vi}{\vskip 0.1in \noindent}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}
\title{\bfseries Uniform Borel Amenability Implies\\ Borel Hyperfiniteness}
\author{G\'abor Elek \and \'Ad\'am Tim\'ar}
\date{}
\begin{document}
\maketitle
\begin{abstract} \vi
Wang recently proved that every Borel action of a countable amenable
group has a Borel hyperfinite orbit equivalence relation. Combining this new method and our earlier work we prove that
every uniformly Borel amenable graph of bounded degree is Borel hyperfinite.
In particular, every Borel graph of bounded degree and uniformly
subexponential growth is Borel hyperfinite.
\end{abstract}



\section{Introduction}

The Kechris--Weiss conjecture is arguably one of the most important
open problems in Borel combinatorics.

\medskip
\noindent\textbf{Conjecture (Kechris--Weiss).}\enspace
\emph{Every Borel amenable countable Borel equivalence relation is
Borel hyperfinite.}
\medskip
\vi
The measure-theoretic analogue of this conjecture is the celebrated
theorem of Connes, Feldman and Weiss~\cite{CFW}.
\vi
In 1984, Weiss~\cite{Wei} asked whether every Borel action of a countable
amenable group has a Borel hyperfinite orbit equivalence relation.
Among the major advances on this special case of the conjecture were
the results of Gao and Jackson~\cite{GJ} for countable abelian groups
and of Conley, Jackson, Marks, Seward and Tucker-Drob~\cite{CJMST23}
for polycyclic groups. Wang~\cite{W} has recently answered Weiss's
question in full.
\vi
In this paper we prove the Kechris--Weiss conjecture under a uniformity
assumption.
\vi
Let $X$ be a standard Borel space and $G\subseteq X\times X$ a symmetric
Borel graph of bounded degree. We write $xGy$ for adjacency and $B(x,r)$
for the closed ball of radius $r$ around $x$ in the graph metric.
Let $E_G$ denote the connectedness relation of $G$.
\vi
We say that $G$ is \emph{Borel hyperfinite} if there are Borel
equivalence relations
\[
 E_1\subseteq E_2\subseteq\cdots
\]
on $X$, each with finite classes, such that $E_G=\bigcup_{n\geq1}E_n$.
\vi
Following our earlier paper~\cite[Definition~1.1]{ET}, we say that $G$ is
\emph{uniformly Borel amenable} if, for every $\e>0$, there exist an
integer $R\geq0$ and a Borel function $p:X\times X\to[0,1]$ such that,
writing $p_x(z)=p(x,z)$, we have
\[
 \supp p_x\subseteq B(x,R),\qquad \sum_z p_x(z)=1\qquad(x\in X)
\]
and
\[
 \norm{p_x-p_y}_1=\sum_z|p_x(z)-p_y(z)|<\e\qquad(xGy).
\]
\vi
\begin{theorem}\label{main}
Every uniformly Borel amenable graph of bounded degree is Borel hyperfinite.
\end{theorem}
\vi
One consequence of Theorem~\ref{main} is that \textbf{every Borel graph
of bounded degree and uniformly subexponential growth is Borel hyperfinite},
answering a question raised in~\cite[p.~879]{CJMST20}.
Bernshteyn and Yu~\cite{BY} proved this for graphs of polynomial growth.
More recently, Greb\'ik, Marks, Rozho\v{n} and Shinko~\cite{GMRS} proved
Borel hyperfiniteness under the pointwise growth bound $\exp(O(r^\gamma))$,
where $\gamma\approx0.1523$. Uniform Borel amenability of graphs of
uniformly subexponential growth follows from a construction of
Tessera~\cite{Tes}, see also~\cite[Example~1(3)]{ET}.
\vi
Theorem~\ref{main} also implies that every free topologically amenable
action of a finitely generated group on a compact metric space has a
Borel hyperfinite orbit equivalence relation~\cite[Example~1(2)]{ET}.
The group may be nonamenable, and no F\o lner condition on the components
is required.
\vi
Wang starts with F\o lner sets in the group, where only a small fraction
of the points lie near the boundary. Uniform Borel amenability gives us
directly what his argument needs, namely a finite list of partitions in
which each fixed vertex lies near a cell boundary in only a small fraction
of the partitions.
\vi
\textbf{AI declaration.} We used ChatGPT -6.3 Astra extensively in developing the mathematical arguments and writing this paper. The Lean formalization was also produced by ChatGPT-6.3 Astra, building on Ruijun Wang’s Lean code. The complete Lean formalization of our paper is available at \url{https://github.com/GaborElek/uniform-borel-amenability}.

\section{Finite lists of partitions}

For a partition $P$ of $X$ write $P(x)$ for the cell containing $x$.
We say that $P$ \emph{pads} $B(x,r)$ if $B(x,r)\subseteq P(x)$.
The \emph{mesh} of $P$ is the supremum of the diameters of its cells. A partition
of finite mesh has finite cells, each contained in one component. All
partitions below are Borel, that is, the relation of belonging to the
same cell is Borel. Repetitions in a list of partitions are allowed.

Fix an integer $M\ge4$ greater than the degree bound. Then
\begin{equation}\label{growth}
 V(r):=\sup_{x\in X}|B(x,r)|\le M^r\qquad(r\in\N).
\end{equation}
Indeed, a walk of length $r$ in which one is also allowed to stay put
has at most $M$ choices at each step. We may assume that $X$ is nonempty.

We use two elementary Borel facts throughout the proof. The
Lusin--Novikov theorem \cite[Theorem~18.10]{Kec} allows us to enumerate
Borel sets with countable sections by partial Borel functions. In
particular, the balls and $E_G$ are Borel relations, by induction on the
radius and then by countable union. Finite sets in a component can be
sorted using a fixed Borel injection of $X$ into $\R$. We can therefore
use a cell itself as a Borel label. We also use the fact that a Borel
graph of bounded degree admits a finite proper Borel coloring
\cite[Proposition~4.6]{KST}.

\begin{lemma}\label{lists}
Suppose $G$ is uniformly Borel amenable. For every integer $r\ge1$ and
every $0<\eta<1$, there is a nonempty finite list $P_1,\ldots,P_\ell$
of partitions of finite mesh satisfying
\begin{equation}\label{pad}
 \frac1\ell\abs{\{i:B(x,r)\not\subseteq P_i(x)\}}\le\eta
 \qquad(x\in X).
\end{equation}
\end{lemma}

\begin{proof}
Put $\xi=\eta/(8V(r))$. Choose the probability measures in the
definition with edge error $\xi/r$ and support radius $R$.
Summing along paths, we get
$\norm{p_x-p_y}_1<\xi$ whenever $d(x,y)\le r$.

We want nearby vertices to choose the same point from their respective
supports. We give a point of large mass several chances to be chosen.
To make these chances comparable at different vertices, we color $X$
with a finite set of colors so that distinct points at distance at most
$2R+r$ have different colors. Denote the coloring by $c$. It is
injective on $B(x,R)\cup B(y,R)$ whenever $d(x,y)\le r$.

Take an integer $m$ with $2V(R)<m\xi$. At $x$ form the set of labels
\[
 T_x=\{(c(z),j):z\in B(x,R),\quad 1\le j\le\lfloor mp_x(z)\rfloor\}.
\]
All these sets belong to the same finite alphabet of colors and ranks.
We have $|T_x|\ge m-V(R)>m/2$. For $d(x,y)\le r$, put
$U=B(x,R)\cup B(y,R)$. The ranks assigned to a fixed point at $x$
and at $y$ are two initial intervals. Consequently
\begin{align*}
 |T_x\triangle T_y|
 &=\sum_{z\in U}|\lfloor mp_x(z)\rfloor-\lfloor mp_y(z)\rfloor|\\
 &\le m\norm{p_x-p_y}_1+|U|<2m\xi .
\end{align*}

For every ordering $\pi$ of the alphabet let $z_\pi(x)$ be the point
giving the first label of $T_x$ in this ordering. This is a Borel map.
Its fibers form a partition of mesh at most $2R$, since any two points
choosing the same center are within $R$ of it.

Choose $\pi$ uniformly among all orderings. The first label in
$T_x\cup T_y$ is uniform on the union. If it lies in the intersection,
the injectivity of $c$ on $U$ implies $z_\pi(x)=z_\pi(y)$. Thus
\[
 \Prb[z_\pi(x)\ne z_\pi(y)]
 \le \frac{|T_x\triangle T_y|}{|T_x\cup T_y|}<4\xi .
\]
Summing over $y\in B(x,r)$ gives an upper bound $4V(r)\xi<\eta$.
Taking the partitions corresponding to \emph{all} orderings proves
\eqref{pad} at every vertex at once.
\end{proof}

Equivalently, one can describe \eqref{pad} by a list of Borel maps
$z_i:X\to X$ with $d(x,z_i(x))\le S$ for some common $S$. At $x$ the
failure counted for index $i$ is that $z_i$ is nonconstant on $B(x,r)$.
Indeed, one may take $z_i(x)$ to be the least point of $P_i(x)$.
Conversely, the fibers of such a map have diameter at most $2S$.
It suffices to obtain the lists for errors $1/b$ with positive integers
$b$, since these errors tend to zero.

If we simply choose one partition from each of a sequence of lists,
the chosen partitions might all miss the same vertex. The point of the following
proposition is to pass from the proportion in \eqref{pad} to an
increasing sequence of equivalence relations that exhausts every
component.

\begin{proposition}[Wang's construction in the graph setting]\label{wang}
Suppose that, for every $r\ge1$ and $0<\eta<1$, $G$ admits a finite
list as in \eqref{pad}. Then $E_G$ is hyperfinite.
\end{proposition}

Theorem~\ref{main} follows by applying Proposition~\ref{wang} to the
lists in Lemma~\ref{lists}. We devote the rest of the paper to the
proof of the proposition.

Why is it difficult to make the partitions increasing? On the integer
line, consider the pairs $\{2j,2j+1\}$ and the shifted pairs
$\{2j+1,2j+2\}$, for $j\in\mathbb Z$. Both partitions have mesh one.
Any equivalence relation containing both has just one infinite class.

There is a simple way to avoid this problem. Given an old partition
and a new one, merge, inside each new cell, all the old cells lying
wholly in it. Leave every old cell that crosses a new boundary intact. In particular, if the old mesh is less than
$R$ and the new cell contains $B(x,2R)$, this operation puts all of
$B(x,R)$ in the same class.

This observation explains why it will suffice to have a fixed number
of candidate partitions at each scale, with a successful candidate for
each $x$ at infinitely many scales. Section~\ref{sync} constructs
the exhaustion assuming a bound on misses along a moving sequence of
vertices. Sections~\ref{three} and~\ref{fourth} establish this bound
using a simultaneous choice lemma. Section~\ref{alphabet} and
Appendix~\ref{app} prove that lemma.

\section{How to exhaust a component}\label{sync}

Throughout the proof of Proposition~\ref{wang} we assume that lists
satisfying \eqref{pad} are available at every radius and with arbitrarily
small error. We use $[q]$ for $\{1,\ldots,q\}$. Fix an integer $R\ge1$.

Think of a rectangular array of partitions with $Q$ rows, which we call
\emph{slots}, and four columns. At $x$ we call a slot successful if
at least one of its four partitions pads $B(x,2R)$. We call a failure
of all four a \emph{miss} at $x$. Even if every vertex has few misses,
two nearby vertices might choose different successful slots. They
would then be using different partitions. To deal with this problem
we need to control misses along a sequence of vertices.

\begin{lemma}[Wang's moving point estimate]\label{moving}
Given integers $R,A\ge1$, there is an integer $K_0$ with the following
property. For every $K\ge K_0$ and every $Q\ge1$ there is an array as
above, of partitions of finite mesh, such that
\begin{equation}\label{travel}
 \sum_{i=1}^{K-1}d(x_i,x_{i+1})>KA
\end{equation}
whenever $1\le s_1<\cdots<s_K\le Q$ and slot $s_i$ is a miss at $x_i$
for each $i$.
\end{lemma}

Taking all the $x_i$ equal, we see that at most $K-1$ slots can be
misses at any given vertex. The stronger conclusion \eqref{travel}
allows us to vary the choice of slot slowly as we move in the graph.
The order of the quantifiers matters here. We can bound the number of
misses before we specify the length of the array. Its mesh may depend
on that length.

We prove Lemma~\ref{moving} in Section~\ref{fourth}. We first give the
argument of \cite[Section~7]{W} that explains the particular form of
the estimate.

\begin{proof}[Proof of Proposition~\ref{wang} assuming Lemma~\ref{moving}]
\step{Encoding the misses}
For a single array write $I_s(x)=1$ if slot $s$ is a miss at $x$ and
$I_s(x)=0$ otherwise. We could count the misses up to slot $s$ at
$x$, but this count might change abruptly along an edge. Instead we
allow ourselves to collect a unit reward for each miss at a vertex of
our choice, paying $1/A$ for each edge we traverse. We must end at $x$.

More precisely, set $F(x,0)=0$ and, for $s=1,\ldots,Q$, put
\[
 F(x,s)=\sup_{y\,E_G\,x}
 \left(F(y,s-1)+I_s(y)-\frac{d(x,y)}A\right).
\]
Inductively $0\le F(x,s)\le s$, so we can take the maximum over
$B(x,sA)$. This proves that $F(\cdot,s)$ is Borel. The formula over the whole component
also shows that $F(\cdot,s)$ is $1/A$-Lipschitz there. Taking $y=x$
and then using this Lipschitz bound at time $s-1$ gives
\begin{equation}\label{increment}
 I_s(x)\le F(x,s)-F(x,s-1)\le1 .
\end{equation}

We claim that $F(x,s)\le K$, independently of $Q$. Expand the recursion
along maximizing vertices $y_1,\ldots,y_s$ and put $y_{s+1}=x$. If we
collect $k$ rewards, the value is
\[
              k-\frac1A\sum_{i=1}^s d(y_i,y_{i+1}).
\]
A value greater than $K$ would require $k>K$ and travel less than
$A(k-K)$. Delete the terminal point and all vertices at which we
collected no reward. This can only shorten the journey. Divide the
remaining sequence, in order, into groups of $K$, ignoring a possible
incomplete last group. By \eqref{travel} the travel within the complete
groups alone exceeds $KA\lfloor k/K\rfloor\ge A(k-K)$, a contradiction.

Interpolate linearly between successive integers. For each $x$ we now
have a nondecreasing $1$-Lipschitz function $F(x,\cdot)$ on $[0,Q]$
with values in $[0,K]$. The spatial Lipschitz bound still holds.
By \eqref{increment}, a slope less than one on $(s-1,s)$ certifies
that slot $s$ is successful at $x$.

\step{Choosing the scales}
We will use an array at each stage $n\ge1$, with parameters
$R_n,A_n,K_n,Q_n$ and function $F_n$. We require
\begin{equation}\label{scales}
 A_n=2^{n+6}R_n,\qquad Q_n=1+K_{n+1},\qquad R_{n+2}>D_n ,
\end{equation}
where $D_n$ bounds the mesh of all partitions through stage $n$.
The middle equality lets a value of $F_{n+1}$ specify a position in
array $n$. The last inequality leaves room to merge old cells two
stages later.

Here is the order in which the choices are made. Start with $R_1=1$
and $R_2=2$. Choose $K_1$ by the lemma. Once $R_n$ is known for
$n\ge2$, choose $K_n$ by the lemma at $R_n,A_n$. This determines
$Q_{n-1}$, so we can now construct array $n-1$, choose $D_{n-1}$ and
take $R_{n+1}>\max\{R_n,D_{n-1}\}$. In particular no mesh bound is
needed before the corresponding array is constructed.

\step{Choosing positions in all the arrays}
At each $x$ we seek real numbers $u_n(x)\in[1,Q_n]$ related by
\begin{equation}\label{least}
 u_n(x)=1+F_{n+1}(x,u_{n+1}(x)).
\end{equation}
The idea is to take the smallest possible solution. If the slopes
immediately to the left of the chosen positions were all one from
some stage on, we could shift all these positions a little to the
left and still have a solution.

To construct the solution, stop at $N$, put $u_N^{(N)}=1$ and use
\eqref{least} backwards. The range bound for $F_{n+1}$ and
\eqref{scales} keep the positions in the required intervals. Increasing
$N$ can only increase the value at the old endpoint, and the maps used
in the recursion are nondecreasing. Thus $u_n=\lim_{N\to\infty}u_n^{(N)}$
exists and is Borel. Continuity gives \eqref{least}. At a fixed $x$
this solution is coordinatewise least even on every tail. Indeed,
any solution on that tail has value at least one at $N$, so backwards
comparison applies before taking the limit.

It follows that for each $x$ there are infinitely many $n$ with
\begin{equation}\label{half}
 F_n(x,u_n(x))-F_n(x,u_n(x)-1/2)<1/2 .
\end{equation}
Otherwise equality holds on a tail, by the Lipschitz bound. On this
tail $F_n(x,u_n(x))\ge1/2$, and hence $u_n(x)\ge3/2$ by applying \eqref{least}
with $F_{n+1}$ on the right. The numbers $u_n(x)-1/2$ would then be an admissible
smaller solution on the tail, since each right hand side in
\eqref{least} also decreases by exactly $1/2$.

The reason for using real positions is that the recursion keeps them
close at nearby vertices. In the finite recursion the two Lipschitz
bounds give, for $x\,E_G\,y$ and $n<N$,
\[
 |u_n^{(N)}(x)-u_n^{(N)}(y)|
 \le |u_{n+1}^{(N)}(x)-u_{n+1}^{(N)}(y)|+\frac{d(x,y)}{A_{n+1}}.
\]
At $N$ the difference is zero. Summing and taking limits, we obtain
\[
 |u_n(x)-u_n(y)|\le d(x,y)\sum_{j>n}A_j^{-1}
                  <1/4\qquad\text{if }y\in B(x,2R_n),
\]
where the last bound follows from \eqref{scales} and $R_j\ge R_n$.

\step{Rounding the positions}
Fix $x$ and a stage satisfying \eqref{half}. Write $u=u_n(x)$. On some
slot $(s-1,s)$ meeting $(u-1/2,u)$ in positive length the slope must
be less than one. Thus some column $j$ in slot $s$ pads $B(x,2R_n)$
and $-1/2<s-u<1$. Every $y$ in this ball therefore satisfies
\[
                 u_n(y)-3/4<s<u_n(y)+5/4 .
\]
An interval of length two, closed on the left and open on the right,
contains exactly one integer of each parity. For $e=0,1$ let
$s_n^e(y)$ be the integer of parity $e$ in
$[u_n(y)-3/4,u_n(y)+5/4)$, moved to the nearest endpoint of $[1,Q_n]$
if it lies outside. For $e$ the parity of $s$ this rule picks $s$
throughout the ball.

Write $P_{n,s,j}$ for the array entries. For each of the eight pairs
$c=(e,j)$, partition $X$ by the label
\[
        y\longmapsto
        \big(s_n^e(y),\,P_{n,s_n^e(y),j}(y)\big).
\]
Call this partition $T_n^c$. Each cell is contained in an array cell,
so its mesh is at most $D_n$. We have shown that for every $x$,
at infinitely many stages some $T_n^c$ pads $B(x,2R_n)$.

\step{Merging the classes}
Fix $c$ and use just the stages of one parity. Begin with equality.
At a stage $n$ of this parity let $E$ be the relation built so far,
and let $T$ denote the equivalence relation of $T_n^c$. Put
\[
 Y=\{y:[y]_E\subseteq [y]_T\},\qquad
 E'=E\cup\big(T\cap(Y\times Y)\big).
\]
The Borel set $Y$ is a union of $E$-classes. Within each $T$-cell we
merge all the old classes lying wholly in it. The other classes stay
unchanged. This gives a Borel equivalence relation extending $E$ and
of mesh at most $D_n$. At stages of the other parity we do nothing.

The previous active stage was $n-2$, so the old mesh is less than
$R_n$ by \eqref{scales}, with the same conclusion for the initial
equality relation. If $T_n^c$ pads $B(x,2R_n)$, the old class of every
$y\in B(x,R_n)$ lies inside that same cell. Hence $B(x,R_n)\subseteq
[x]_{E'}$.

We have constructed sixteen increasing sequences, one for each $c$ and
each parity of the stages. For every $x$ one sequence succeeds infinitely
often, and its union therefore contains the entire component of $x$ in
one class. For each sequence with union $E^\infty$ the set
\[
                  \{x:\forall y\ (x\,E_G\,y\ \Longrightarrow\
                                    x\,E^\infty\,y)\}
\]
is invariant and Borel, by countability of the sections of $E_G$.
These sixteen sets cover $X$. On each component use the first sequence
whose set contains it. This Borel choice gives the required exhaustion.
\end{proof}
\section{Three columns for a fixed point}\label{three}

We construct the four columns in two steps. The first three will leave
at most $H$ misses at any one vertex, where $H$ is independent of the
number $Q$ of slots. Once these columns have been fixed, a sequence
$x_1,\ldots,x_K$ can witness a violation of \eqref{travel} for at most
$H^K$ choices of slots. We will use the fourth column to rule out all
these possibilities.

Write $G_r$ for the graph joining distinct vertices at distance at most
$r$. We need the following simultaneous choice lemma of Wang
\cite[Section~3]{W}. We state it in terms of names because the slots
still needing attention will vary from vertex to vertex.

\begin{lemma}[Simultaneous choices]\label{choices}
Let $D\ge2$ bound the degree of $G_r$, and let $0<\e<1/2$. Suppose
that each $x$ has a set $I_x$ of at most $m$ names drawn from a common
finite set. For each $i\in I_x$ let $A_{xi}$ be a subset of a nonempty
finite alphabet $\Omega$. The sets $A_{xi}$ may be empty. All these data are Borel. There is an absolute
constant $C$ such that if
\begin{equation}\label{size}
                    m\ge C\e^{-C}\log^2(2D),
\end{equation}
we can assign letters to some of the names at each vertex in a Borel
way, with the following properties.
\begin{enumerate}
\item Each assigned letter belongs to $A_{xi}$.
\item If $xG_ry$ and the same name is assigned a letter at both
vertices, the letters agree.
\item At every $x$ the number of assigned names is at least
$\displaystyle\sum_{i\in I_x}|A_{xi}|/|\Omega|-\e m$.
\end{enumerate}
\end{lemma}

The sum is the expected number of acceptable choices at $x$ if we
choose one uniform letter for each name and use it everywhere. The
lemma achieves nearly this number at every vertex, allowing a name
to go unassigned. Two features of the bound are essential. It uses
the number of names at a vertex, however large their union over $X$
may be. Also, by \eqref{growth}, $\log^2(2D)$ can be taken to be of
order $r^2$. We prove the lemma in Section~\ref{alphabet} and the
appendix.

\begin{lemma}[Fixed point estimate]\label{fixed}
There exists $C_M$ such that for every pair of positive integers $b,Q$
there is an array of $Q$ slots and three columns of partitions of finite
mesh for which, at every $x$, at most $C_M b^2$ slots have the property that none of
their three partitions pads $B(x,b)$.
\end{lemma}

\begin{proof}
We follow \cite[Section~4]{W}. We will fill in the cells gradually,
starting at a large scale and working down to $b$. At scale $R$, an
entry of the array is a partial Borel labeling. Its fibers have uniformly
bounded diameter, and two labeled vertices within distance $R$ have
the same label. The latter condition leaves room to enlarge the fibers
at the next scale. A slot is \emph{vacant} at $x$ if none of its three
columns labels $x$.

\step{One change of scale}
Suppose each vertex has at most $h$ vacant slots at scale $R=kr$,
where $k\ge32$ and $r\ge1$ are integers. We pass to scale $r$.
In each entry let $U$ be the old labeled domain and put
$u(x)=d(x,U)$, with the convention $\inf\varnothing=\infty$.
All the distances used in this step refer to the old domains.
They are Borel by testing balls of increasing radius. If $u(x)\le R/3$,
all closest points have the same old label, since they are at distance
at most $2R/3$ from one another.

First, wherever $u(x)\le R/8$, give $x$ the nearest old label. This
extends every old fiber to its entire $R/8$-neighborhood. Indeed, any
old point within $R/8$ of $x$ has the same label as a closest point.
After these compulsory assignments the names at $x$ are the slots
still vacant there. Write $h_x$ for their number, so $h_x\le h$.

Choose a list as in \eqref{pad} at radius $r$ with error $1/k$. For
one column we offer a pair $(t,P)$ consisting of an integer
$\lceil R/8\rceil\le t\le\lfloor R/3\rfloor$ and an indexed partition
from this list. The pair gives a label by either of two rules.
\begin{enumerate}
\item If $u(x)\le t$, copy the nearest old label.
\item If $u(x)>t+r$ and $P$ pads $B(x,r)$, give $x$ the new label
$P(x)$, tagged by the current step and the index of $P$.
\end{enumerate}
Otherwise the pair gives no label. The gap of width $r$ ensures that
two points within distance $r$ using the same pair cannot apply
different rules. The second rule also works when $u(x)=\infty$.

A letter for a vacant slot is a triple of pairs, one for each column.
It is acceptable if at least one pair gives a label. Under the uniform
distribution there are at least $R/8$ possible thresholds and at most
$r$ of them satisfy $t<u(x)\le t+r$. The probability of failure in
one column is at most $8/k+1/k$. By independence the fraction of
unacceptable letters is at most $(10/k)^3$.

Apply Lemma~\ref{choices} with $D=\max\{2,V(r)\}$ and
\[
 m=\max\{h,\lceil C\e^{-C}\log^2(2D)\rceil\}.
\]
For each assigned triple use all pairs that give a label. The number
of vacancies remaining at $x$ is at most
\begin{equation}\label{vacant}
 (10/k)^3h_x+\e m
 \le \big((10/k)^3+\e\big)h+C'\e^{-C'}\log^2(2V(r)).
\end{equation}

\step{Consistency of the labels}
Consider two vertices within distance $r$ labeled in the same entry.
If both used assigned triples, their triples agree. Two copies of old
labels coincide because their source points are at distance at most
$2R/3+r\le R$. Two new labels coincide by padding, and the gap between
the rules excludes a mixed pair. If one assignment was compulsory,
the other vertex is within $R/8+r$ of the old domain, which rules out
a new label for every threshold. The same distance estimate for the
source points applies. Each old fiber grows by at most $R/3$, and a
new fiber lies in one cell of a partition of finite mesh. Thus we again
have partial labelings, now at scale $r$.

\step{Why three columns suffice}
Let $k=8000$, $\e=1/(8k^2)$ and $\theta=(10/k)^3+\e$. Then
$\theta k^2=1/4$. The third power here is the gain from making three
independent choices. It lets us reduce the vacancy bound faster than
the square of the scale decreases.

Put $s_j=bk^j$ and choose $J\ge1$ large enough that $Q\le s_J^2$.
Start at $s_J$ with all entries empty and apply the preceding step
down to $s_0$. Let $h_j$ be the maximum number of vacancies at one
vertex at scale $s_j$. By \eqref{vacant} and \eqref{growth},
\[
 h_J=Q,\qquad
 \frac{h_j}{s_j^2}\le\frac14\frac{h_{j+1}}{s_{j+1}^2}+C''_M
                    \qquad(0\le j<J).
\]
The geometric sum bounds $h_1$ by a constant times $b^2$, uniformly
in $Q$. Every slot occupied at $x$ at scale $s_1$ has a column whose
compulsory extension covers $B(x,b)$, since $s_1/8\ge b$. Finish by
giving the remaining unlabeled vertices separate singleton labels
in each entry. The resulting partitions have finite mesh and only
slots vacant at scale $s_1$ can fail at $x$.
\end{proof}
\section{The fourth column}\label{fourth}

To pass from a fixed point to a moving point we need a random
partition whose behavior near $x$ is determined by random choices in
a bounded neighborhood of $x$. Simply picking a random member of
\eqref{pad} would use the same random index everywhere. We first
explain how local choices can be made Borel while avoiding every
forbidden pattern.

\subsection{A local lemma}
Place one variable at each vertex, taking values in a finite set with
the uniform law, independently. A test at $x$ specifies a bad set of
assignments on $U_x=B(x,L)$, where $L\ge1$ is fixed. The sets of bad
assignments are Borel in $x$, with the variables in a ball listed in
the order fixed in Section 2. All probabilities in the argument involve
only finitely many variables.

\begin{lemma}[Wang's local lemma]\label{local}
Suppose each test has probability at most $p>0$, and each $U_x$
meets at most $m_0$ of the sets $U_y$, counting $U_x$ itself. If
$4m_0\sqrt p<1$, there is a Borel assignment avoiding every bad set.
\end{lemma}

\begin{proof}
We give the argument of \cite[Section~5]{W}, using \eqref{pad}
to obtain finite sets with equal weights.

\step{Which tests are seen together}
Take a list of length $\ell$ at radius $L$ with error $1/(2V(L))$.
Call each cell of each indexed partition a \emph{chart}. A chart
sees test $x$ if it meets $U_x$. Each variable belongs to exactly
$\ell$ charts. Each test is seen by at most $2\ell$ charts. Indeed,
each padding partition contributes one, and at most
$\ell/(2V(L))$ other partitions contribute at most $V(L)$ each.
Every chart sees finitely many tests.

Within a chart form the finite graph on the tests it sees, joining
two tests if their full domains intersect. We will maintain one
nonnegative number $z_{xC}$ for each test $x$ seen by chart $C$.
The following finite calculation describes the constraint on the
numbers in a single chart.

\step{The constraint in a chart}
Suppress $C$ in the notation. For a subset $W$ of the vertices of the
finite graph put
\[
 P(W)=\sum_{\substack{J\subseteq W\\J\ {\rm independent}}}
                   (-1)^{|J|}\prod_{i\in J}z_i .
\]
Call the numbers admissible if $P(W)>0$ for all $W$, including
$P(\varnothing)=1$. In particular $0\le z_i<1$. Writing $N(i)$ for
the open neighborhood and $B=W\setminus\{i\}$, we have
\begin{equation}\label{poly}
            P(W)=P(B)-z_iP(B\setminus N(i)).
\end{equation}
This splits the sum according to whether the independent set contains
$i$.

Initially take every $z_i=\sqrt p$. Induction on $|W|$ gives
$P(W)/P(B)\ge1-1/(2m_0)$ for all $i\in W$. Indeed, by the induction
hypothesis deleting the neighbors of $i$ from $B$ gives a ratio at
most $(1-1/(2m_0))^{-m_0}\le2$. Now use \eqref{poly} and
$2\sqrt p<1/(2m_0)$. This proves initial admissibility.

We next describe exactly how the numbers on a clique $J$ may be
changed, with all numbers off $J$ fixed. Let $B$ now be the entire
complement of $J$ in the chart graph and set
\[
                   c_i=\frac{P(B\setminus N(i))}{P(B)}
                   \qquad(i\in J).
\]
The necessary and sufficient condition for new nonnegative values is
\begin{equation}\label{clique}
                         \sum_{i\in J}c_i z'_i<1.
\end{equation}
For the full graph this follows at once since an independent set uses
at most one member of $J$. To check all subsets, we explain why the
coefficient $c_i$ can only decrease when $B$ is replaced by a subset.

For admissible numbers the deletion ratio $P(W\setminus T)/P(W)$
is nondecreasing under enlargement of $W$ with $T$ fixed. For a single
deletion of $i\in W$ the ratio is, by \eqref{poly},
\[
         \left(1-z_i\,\frac{P(B'\setminus N(i))}{P(B')}\right)^{-1},
               \qquad B'=W\setminus\{i\}.
\]
The inner ratio has a smaller ambient set. This proves monotonicity
by induction on the size of the larger ambient set, first for a single
deletion and then for any $T$ by deleting its elements in a fixed order
and multiplying the ratios. A deletion of an absent element has ratio
one, the smallest possible value. Applying this on the complement of
$J$ proves the assertion about $c_i$, and hence \eqref{clique}.

\step{Fixing one variable}
Let $a_x$ be the probability of the bad set at $x$ given the values
already fixed, computed with the remaining variables uniform and
independent. In addition to admissibility in every chart we maintain
\begin{equation}\label{product}
                 a_x\le\left(\prod_{C\ {\rm seeing}\ x}
                                     z_{xC}\right)^{1/\ell}.
\end{equation}
Initially this holds because there are at most $2\ell$ factors, all
equal to $\sqrt p$.

Suppose we are about to fix the variable at $v$. The affected tests
$J=\{x:v\in U_x\}$ form a clique in each of the $\ell$ charts containing
$v$. For a possible value $b$ let $a_x(b)$ be the resulting probability
and put $r_x(b)=a_x(b)/a_x$ if $a_x>0$. If $a_x=0$ then all $a_x(b)$
are zero and we put $r_x(b)=1$. Each $r_x$ has mean one.

In each chart $C$ containing $v$, compute the coefficients of
\eqref{clique} for $J$ and set
\[
 d_C(b)=1-\sum_{x\in J}c_{xC}z_{xC}
              +\sum_{x\in J}c_{xC}z_{xC}r_x(b).
\]
This is positive by admissibility and has mean one. Choose the first
$b$ for which the average of $d_C(b)$ over these $\ell$ charts is at
most one. In these charts only, for $x\in J$, replace
\[
                     z_{xC}\quad\text{by}\quad
                z'_{xC}=\frac{z_{xC}r_x(b)}{d_C(b)} .
\]
The denominator is strictly larger than the last sum defining it,
so \eqref{clique} holds. For an affected test the right hand side of
\eqref{product} is multiplied by
\[
               \frac{r_x(b)}{(\prod_{C\ni v}d_C(b))^{1/\ell}}
                       \ge r_x(b)
\]
by the arithmetic--geometric mean inequality. This proves
\eqref{product} for the new probabilities.

\step{Making the choices Borel}
Join variables that lie in a common chart or in a common test domain.
This is a bounded-degree Borel graph by the mesh bound and \eqref{growth}.
Use a finite proper Borel coloring and fix one color at a time.
Variables of the same color affect disjoint families of charts and
disjoint families of tests, so the updates just described can be made
simultaneously. They are Borel finite computations. At the end each
$a_x$ is zero or one, and \eqref{product} is strictly below one.
\end{proof}

\subsection{A partition determined by local variables}
Fix $R\ge1$ and $0<\eta<1$. We construct a random partition of mesh
at most $S$ such that the probability of missing $B(x,2R)$ is at most
$\eta$ at each $x$. The test for this miss will use only variables
in $B(x,2R+S)$.

Take a list $P_1,\ldots,P_\ell$ at radius $2R$ with error
$\delta=\eta/(4V(2R))$, and let $S$ be an integer bounding its mesh. For each $i$
choose the least point $z_i(x)$ of $P_i(x)$ in the fixed Borel order.
At each vertex $z$ place a vector of $\ell$ independent priorities,
uniform on $[N]$, with the vectors independent over vertices. The
priority of $(i,z)$ is coordinate $i$ at $z$. A vertex $x$ looks at
the list
\[
                         \{(i,z_i(x)):i\in[\ell]\}
\]
and takes as its label the pair with least priority, breaking ties by
index. Vertices with equal labels lie in a single cell of the
corresponding $P_i$. This proves the mesh and locality assertions.

For $y\in B(x,2R)$ the two lists agree in at least $(1-\delta)\ell$
places. Their symmetric difference has size at most $2\delta\ell$.
The probability of any tie in their union is at most $2\ell^2/N$,
which we make at most $\delta$. Conditional on no tie, the minimum is
uniform on the union, and with probability at least $1-2\delta$ it
belongs to the intersection. Summing the disagreement bound $3\delta$
over the ball proves the desired estimate.

\begin{proof}[Proof of Lemma~\ref{moving}]
We now use the counting argument of \cite[Section~6]{W}. Given $R,A$,
let $H=\max\{1,\lceil C_M(2R)^2\rceil\}$ from Lemma~\ref{fixed}.
Construct the local random rule above with
$\eta=M^{-14A}/H$. Its mesh bound $S$ is now fixed. Choose $K_0$
so that $K_0 A\ge 2R+S$. All these choices precede $Q$.

Given $K\ge K_0$ and $Q$, take the first three columns from
Lemma~\ref{fixed} with $b=2R$. Use independent copies of the local
rule for the fourth column in the $Q$ slots. The variable at a vertex
is the vector of its priorities over all slots.

The bad test at $x$ is the existence of $x_1=x,x_2,\ldots,x_K$ and
strictly increasing slots with misses in all four columns and total
travel at most $KA$. It uses only variables in $B(x,L)$ with
$L=KA+2R+S\le2KA$. The first three columns are fixed Borel data.
Only the dependence on the random variables matters for $L$.

The $K-1$ travel distances are nonnegative integers of sum at most
$KA$. For a given distance sequence, \eqref{growth} bounds the number
of vertex sequences by $M^{KA}$. Thus there are at most
\[
                  \binom{KA+K-1}{K-1} M^{KA}\le M^{3KA}
\]
vertex sequences to consider. For each sequence the first three
columns leave at most $H^K$ choices of slots. For each such choice
the chance of all fourth-column misses is at most $\eta^K$, because
the slots are distinct even when vertices repeat. The bad probability
is therefore at most $p=M^{3KA}(H\eta)^K=M^{-11KA}$.

Each test domain meets at most $m_0= M^{4KA}$ domains, since their
centers lie within distance $2L$. Now $4m_0\sqrt p\le 4M^{-3KA/2}<1$.
Lemma~\ref{local} gives Borel priorities avoiding every bad test.
The resulting fourth column proves \eqref{travel}.
\end{proof}
\section{Simultaneous choices}\label{alphabet}

It remains to prove Lemma~\ref{choices}. We explain first why a bound
for two letters leads to a bound independent of the alphabet size.
We then prove the two-letter case by repeatedly improving an assignment
on finite cells. The finite calculation underlying this improvement
is given in the appendix. This section and the appendix follow
\cite[Section~3]{W}.

\subsection{From signs to arbitrary letters}
Suppose for now that Lemma~\ref{choices} holds for $\Omega=\{-1,1\}$
with constant $C_0$. Add dummy names with empty acceptable sets to
give every vertex exactly $m$ names. Write the letters of $\Omega$ at
the leaves of a complete binary tree of height $h$, repeating each
letter either $\lfloor 2^h/|\Omega|\rfloor$ or
$\lceil 2^h/|\Omega|\rceil$ times. Choose $h$ so large that
$|\Omega|/2^h\le\e/2$. For any subset of letters its proportion among
the leaves differs from its uniform probability by at most $\e/2$.

At each vertex make one copy of this tree for each name. Enter a letter
at a leaf precisely when it is acceptable there. Work upwards. At depth
$j$, with the root at depth zero, a new name is a pair consisting of
an original name and a node at depth $j$. Allow the left or right sign
when the corresponding child has an entry. Use the binary lemma with
$m2^j$ names and tolerance $\e_j=\e/(4(j+1)^2)$. At a node assigned a
sign, copy the entry from the chosen child. Leave all other nodes empty.

At corresponding nodes occupied at both ends of an edge, the entries
agree. This holds at the leaves and passes to a parent because the two
signs agree. At each vertex the number of allowed signs at depth $j$
equals the number of occupied children at depth $j+1$. Thus the
occupied fraction drops by at most $\e_j$ in passing to the parents.
The binary size requirement holds at every depth after increasing
$C$ in \eqref{size}, since
\[
       \sup_{j\ge0}2^{-j}(j+1)^{2C_0}<\infty .
\]
As $\sum_j\e_j\le\e/2$, the root entries prove the desired assertion.
This is why we need polynomial dependence on the reciprocal tolerance
in the two-letter case.

\subsection{Representing the two signs by angles}
We now use only the alphabet $\{-1,1\}$, again with exactly $m$ names
at each vertex. Write $y\sim x$ when $y=x$ or $xG_ry$. Match the
names at $x$ bijectively to those at $y$, fixing common names and
matching the rest in a fixed order. The reverse matching is the inverse
and the loop matching is the identity. Write $i'$ for the match of $i$
across $xy$.

For each name we seek an angle $u_{xi}\in[0,\pi]$. Its cosine will
determine a sign. We want about half of the angles for which $+1$ is
allowed to have positive cosine, and likewise for $-1$. We also want
small angle differences across edges on common names. We measure the
first requirement by
\[
 H_x=\sum_{\sigma=\pm1}\sum_{l=1}^N
 \left(\frac1m\sum_{i:\,\sigma\in A_{xi}}\cos(lu_{xi})\right)^2 .
\]
These cosine averages would vanish for uniformly distributed angles.
We will specify $N$ shortly.

For the second requirement put
\[
 g^i_{xy}=
 \begin{cases}
 (u_{xi}-u_{yi'})^2&\text{if }i=i',\\
 0&\text{otherwise}.
 \end{cases}
\]
Introduce real variables $b^i_{xy}=-b^{i'}_{yx}$, zero on loops.
These allow part of the cost of an edge to be transferred from one
endpoint to the other. For $\kappa>0$ define
\begin{equation}\label{cost}
 e_{xi}=\frac1\kappa\log\sum_{y\sim x}
             \exp\big(\kappa(g^i_{xy}+b^i_{xy})\big),\qquad
 G_x=H_x+\av e_x,\qquad
 \av e_x=\frac1m\sum_{i\in I_x}e_{xi}.
\end{equation}
The loop gives $e_{xi}\ge0$. Since the logarithmic expression bounds
each $g^i_{xy}+b^i_{xy}$ from above, the two orientations give
\begin{equation}\label{edgecost}
                         2g^i_{xy}\le e_{xi}+e_{yi'}.
\end{equation}

\step{Reading off the signs}
Set $t=\e/100$. We shall assign $\sigma$ only when allowed and
$\sigma\cos u_{xi}>t$. To count such names, approximate
\[
             \phi_\sigma(v)=
              \min\{1,\max\{0,(\sigma\cos v-t)/t\}\}
\]
within $t$ uniformly by a cosine polynomial of degree $N\le C t^{-4}$.
Indeed, convolve with the Fej\'er kernel
$(N+1)^{-1}|\sum_{j=0}^N e^{ijv}|^2$ using normalized arc length.
It has integral one. The geometric sum formula bounds it by
$C/(Nv^2)$ for $0<|v|\le\pi$, so the mass outside $|v|\le N^{-1/2}$
is at most $C/\sqrt N$. Inside that interval use the Lipschitz bound
$1/t$ for $\phi_\sigma$. The resulting error is at most
$C/(t\sqrt N)$, giving the asserted choice of $N$. The coefficients
have absolute value at most two and the constant term is the mean
of $\phi_\sigma$, at least $1/2-2t$ by considering
$\sigma\cos v\ge2t$.

Suppose $G_x\le\delta$ everywhere. Each normalized cosine sum in
$H_x$ has absolute value at most $\sqrt\delta$. Summing the polynomial
on the names allowing $\sigma$ and dividing by $m$, we see that the
fraction of names eligible for this sign is at least
\[
           \frac{|\{i:\sigma\in A_{xi}\}|}{2m}-4t-2N\sqrt\delta .
\]
Here we used $\phi_\sigma\le\one_{\{\sigma\cos v>t\}}$ and allowed
for the uniform approximation error. The two sets of eligible names
are disjoint, and the sum of the two numerators in the displayed
bound is $\sum_{i\in I_x}|A_{xi}|$. Discard names with $e_{xi}\ge t^2$, at most a fraction
$\delta/t^2$. Opposite remaining signs on a common name would require
an angle difference greater than $2t$, by the Lipschitz bound for
cosine. This contradicts \eqref{edgecost}. Fix $0<\delta<1$ so that
\[
                   8t+4N\sqrt\delta+\delta/t^2\le\e .
\]
We can take $\delta^{-1}$ polynomially bounded in $\e^{-1}$.
It remains to make $G_x\le\delta$ simultaneously at all vertices.

\subsection{Improving the costs on finite cells}
For a finite set $V\subseteq X$ let $\partial V$ consist of the vertices
in $V$ having a $G_r$-neighbor outside $V$. We will change the angles
only on $V\setminus\partial V$ and the variables $b$ only on edges
internal to $V$. Thus no cost outside $V$ changes.

\begin{lemma}[Finite improvement]\label{descent}
There are positive constants $A_\e,B_\e,a_\e$ with
$A_\e,B_\e,a_\e^{-1}$ bounded by polynomials in $\e^{-1}$ such that,
for
\[
 \kappa=A_\e\log(2D),\qquad \tau=a_\e/\kappa,\qquad
 m\ge B_\e\kappa^2,\qquad L\ge100/\tau ,
\]
the following holds. For any nonempty finite $V$ and $0<s\le\delta/6$
one can make the changes described above so that, for every $x\in V$,
\begin{equation}\label{improve}
 G_x^{\rm new}\le\max\{G_x^{\rm old},\delta/2\}
                       -s+sL\one_{\partial V}(x)+s/4 .
\end{equation}
The changes can be chosen as Borel functions of the finite data.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{choices} given Lemma~\ref{descent}]
Use \eqref{pad} at radius $r$ with error $1/(4L)$, with $L\ge1$
as in the lemma. Let $\ell$ be the length of the list and take
$s=\delta/(16(L+1)\ell)$. In one round go through the list in order.
For each partition perform the improvement on all cells simultaneously.
This is possible since edges between cells have both angles and their
$b$ variables fixed. The finite data are Borel by the enumeration
described in Section 2.

If the cost at a vertex stays above $\delta/2$ throughout a round,
then \eqref{improve} decreases it by at least
\[
                    3s\ell/4-sL\ell/(4L)=s\ell/2 .
\]
If it ever falls to $\delta/2$ or below, including at the beginning
of the round, it ends the round below $\delta$, since the subsequent
increase above $\delta/2$ is at most $s(L+1)\ell$. In particular, a
vertex ending a round below $\delta$ stays below $\delta$ at the end
of every later round.

Starting with all variables zero gives $G_x\le2N+\log(D+1)/\kappa$
uniformly. A fixed finite number of rounds therefore suffices.
Reading off the signs and then applying the binary tree argument proves
the lemma, since $B_\e\kappa^2$ is bounded by the right hand side of
\eqref{size} for an appropriate absolute $C$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
With Lemma~\ref{descent}, proved in Appendix~\ref{app}, the simultaneous
choice lemma is established. Lemma~\ref{fixed} now gives three columns
with a bound independent of the number of slots. Lemma~\ref{local}
allows us to choose the fourth column, so Lemma~\ref{moving} holds.
The construction in Section~\ref{sync} proves Proposition~\ref{wang}.
Applying it to Lemma~\ref{lists} gives the theorem.
\end{proof}
\appendix
\section{Proof of the finite improvement lemma}\label{app}

We give the finite argument in detail because the power of $\log(2D)$
in Lemma~\ref{choices} depends on it. The difficulty in
\eqref{improve} is to lower many costs at once. We minimize a penalty
for violating the desired inequalities. If the minimizer fails to
give the full improvement, its first derivatives produce a reversible
system of weights. We use these weights to find variations for which
every individual cost has zero first derivative and the weighted sum
has negative second derivative.

In this appendix $C$ denotes an absolute constant, $C_\e$ a quantity
bounded by a polynomial in $\e^{-1}$ and $c_\e$ a positive quantity whose
reciprocal is so bounded. These may change from line to line. We use
the parameters of Lemma~\ref{descent}, with $\kappa\ge1$, $0<\tau\le1$,
$A_\e\ge1$ and $De^{-\kappa}\le\tau/100$. We justify all parameter
choices at the end. Sums over edges count both orientations, with each
loop counted once. A bar denotes the average over the $m$ names at
the initial vertex.

\subsection{The minimization and its first derivatives}
Put $c_x=1-L\one_{\partial V}(x)$ and
$d_x=\max\{G_x^{\rm old},\delta/2\}$. With the boundary restrictions
of the lemma, minimize over all free variables and $0\le q\le s$ the
function
\begin{equation}\label{penalty}
 \Phi=\sum_{x\in V}(G_x-d_x+qc_x)_+^3-\frac{s^2q}{64},
                      \qquad a_+=\max\{a,0\}.
\end{equation}
The old values at $q=0$ give zero. On the nonpositive sublevel set
every $G_x-d_x+qc_x\le s/4$, since its positive part cubed is at most
$s^3/64$. Thus each $e_{xi}$ is at most $m(d_x+s(L+1))$. Applying
$g^i_{xy}+b^i_{xy}\le e_{xi}$ in both directions bounds the internal
$b$ variables in absolute value. A minimum exists on a compact box.

The choice of a minimizer is Borel. Order the finitely many coordinates,
bound the internal $b$ variables by the next larger integer given by the
preceding bounds, and repeatedly bisect the box in every coordinate.
At each step retain the first closed subbox with the same minimum.
The minimum on each box is Borel in the data, by taking the infimum
on a countable dense grid in rescaled coordinates. The nested boxes
determine a Borel point. We may use unrestricted differential tests in
the free angles at this point. Folding a real angle $v$ to
$\arccos(\cos v)$ preserves all the integer cosine terms, fixes all
prescribed angles and cannot increase any distance between angles.
The minimum therefore remains a minimum when free angles range over
$\R$.

If $q=s$, we have \eqref{improve}. Suppose henceforth that $q<s$.
Write
\[
 w_x=3(G_x-d_x+qc_x)_+^2,\qquad w(U)=\sum_{x\in U}w_x .
\]
The right derivative in $q$ is nonnegative, so
\begin{equation}\label{mass}
 w(V)-Lw(\partial V)\ge s^2/64,\qquad
 w_x>0\ \Longrightarrow\ G_x\ge\delta/3.
\end{equation}
The second assertion uses $d_x\ge\delta/2$ and $qc_x\le s$.

For $y\sim x$ define
\[
 K^i_{xy}=\exp\big(\kappa(g^i_{xy}+b^i_{xy}-e_{xi})\big),\qquad
 Q^i_{xy}=w_x K^i_{xy}.
\]
Each row of $K^i$ sums to one. Differentiating \eqref{penalty} in
one internal $b$ variable, with the opposite variable changing by
the negative amount, gives
\begin{equation}\label{balance}
                      Q^i_{xy}=Q^{i'}_{yx}\quad(x,y\in V).
\end{equation}
Consequently $\av Q_{xy}=\av Q_{yx}$ and internal neighbors of a
positive-weight vertex have positive weight. Put
$a^i_{xy}=2(u_{xi}-u_{yi'})$ on common names and zero on other matches.
At a positive-weight vertex off $\partial V$, differentiation in
$u_{xi}$ gives
\begin{equation}\label{station}
              \partial_i H_x+\frac2m\sum_{y\sim x}K^i_{xy}a^i_{xy}=0 .
\end{equation}
Indeed, by \eqref{balance} both orientations give the same weighted
derivative of the squared difference. We divided by $w_x$.

\subsection{Finding a large interior set}
Let $T$ consist of the positive-weight vertices outside $\partial V$
for which $w_y\le e^\kappa w_x$ for every neighbor $y$. Charge each
excluded interior vertex of positive weight to one neighbor violating
this inequality. Each neighbor receives at most $D$ charges. Thus
\[
 w(V\setminus T)\le(L^{-1}+De^{-\kappa})w(V)\le\tau w(V)/50.
\]
In particular $T$ is nonempty. By symmetry, the flow from $T$ to its
complement in $V$ is at most $w(V\setminus T)\le\tau w(T)/4$.

We also need a bound on the size of the transfers at vertices in $T$.
Multiplying the formulas for the two orientations and using
\eqref{balance} gives, for $x\in T$,
\[
 K^i_{xy}=\sqrt{w_y/w_x}\,
    \exp\big(\kappa(g^i_{xy}-(e_{xi}+e_{yi'})/2)\big).
\]
Since $g^i_{xy}\le\pi^2$ and $e_{yi'}\ge0$, summing in $y$ yields
$1\le(D+1)\exp(\kappa(\pi^2+1/2-e_{xi}/2))$. Hence $e_{xi}\le C$ and
\begin{equation}\label{moment}
                   \sum_y K^i_{xy}|b^i_{xy}|^2\le C\qquad(x\in T).
\end{equation}
Indeed $b^i_{xy}=e_{xi}-g^i_{xy}+\kappa^{-1}\log K^i_{xy}$.
Under the row distribution the probability of $-\log K^i_{xy}>v$
is at most $\min\{1,(D+1)e^{-v}\}$. Integrating this bound against
$2v\,dv$ gives a second moment at most $C\log^2(2D)$.

\subsection{Functions of small energy supported in the interior}
We want to move a common angle by nearly the same amount at neighboring
vertices. We therefore look for functions supported in $T$ whose
energy is small relative to their squared norm. We will need a whole
family of them to estimate the correction in Section~\ref{correct}.

For functions on positive-weight vertices use the inner product with
weights $w$, extending the functions by zero as needed. Put
\[
 \norm{h}_w^2=\sum_{x\in V}w_x h_x^2,\qquad
 \E(h)=\frac12\sum_{x,y\in V}\av Q_{xy}(h_x-h_y)^2,
\]
where nonedges have weight zero. At a positive-weight vertex $x$
the associated operator is given by
\[
             L_0h(x)=\sum_{y\in V}\av K_{xy}(h_x-h_y).
\]
For $S\subseteq T$ write $\E_S,L_S$ for the versions using only edges
with both endpoints in $S$. In particular $\E_S$ does not charge
edges leaving $S$.

Choose $0\le\chi\le1$ supported in $T$ to maximize
\[
             \tau\norm{\chi}_w^2-\E(\chi)
                       -(\tau/4)w(\{x:\chi_x>0\}).
\]
The function being maximized is upper semicontinuous and is positive
at $\one_T$ by the flow bound. Thus $S=\{x:\chi_x>0\}$ is nonempty.
For $x\in S$,
\[
                         0\le L_0\chi(x)\le\tau\chi_x .
\]
At $0<\chi_x<1$ the second inequality is equality by differentiation.
At $\chi_x=1$ the left derivative gives the upper bound and the lower
bound follows since $\chi_y\le1$. Expanding the square now gives
\begin{align}
 \E(\chi h)&=\ip{L_0\chi}{\chi h^2}
       +\tfrac12\sum_{x,y\in S}\av Q_{xy}\chi_x\chi_y(h_x-h_y)^2
                  \notag\\
           &\le\tau\norm{\chi h}_w^2+\E_S(h). \label{multiply}
\end{align}

The support penalty ensures that $\chi$ cannot be too small on a
region carrying a function of small energy. To see this, compare the
maximum with the value at $\chi(1-a)$ for $0\le a\le1$ on $S$. The
saving in the penalty is bounded by the loss in the other two terms.
Using \eqref{multiply} gives
\begin{align*}
 \tfrac{\tau}{4}w(\{a=1\})
 &\le \tau\ip{\chi^2}{2a-a^2}
      -2\ip{L_0\chi}{\chi a}+\E(\chi a)\\
 &\le 2\tau\ip{\chi^2}{a}+\E_S(a).
\end{align*}
For $v>0$ take $a_x=\min\{1,(2|h_x|/v-1)_+\}$ on $S$ and integrate
against $2v\,dv$. At $x$ we have $a_x=1$ up to $v=|h_x|$ and $a_x=0$
from $v=2|h_x|$ onwards. For $u=|h_x|\ge u'=|h_y|$ the difference is
supported on $[u',2u]$ and is bounded by $\min\{1,2(u-u')/v\}$.
If $u'\le u/2$ its squared integral with this weight is at most
$4u^2\le16(u-u')^2$. Otherwise it is at most
$8\log(4)(u-u')^2$. We conclude that
\begin{equation}\label{retained}
        \tfrac{\tau}{4}\norm h_w^2
             \le 8\tau\norm{\chi h}_w^2+16\E_S(h).
\end{equation}

Take a weighted orthonormal eigenbasis $(h_d)$ of $L_S$ in order of
increasing eigenvalues $\lambda_d$. Let $\eta=\tau/128$ and let $p$
count the eigenvalues at most $\eta$, including multiplicities. We have
$p\ge1$ since constants are in the kernel. For $d\le p$ put
$f_d=\chi h_d$, extended by zero, and $U=\sum_{d\le p}\norm{f_d}_w^2$.
By \eqref{retained} each $\norm{f_d}_w^2\ge1/64$. Hence
\begin{equation}\label{family}
 U\ge p/64,\qquad \E(f_d)\le2\tau\norm{f_d}_w^2,\qquad
 \sum_{d\le p}|\ip{f_d}{z}|^2\le\norm z_w^2.
\end{equation}
The energy bound uses \eqref{multiply} and $\lambda_d\le\tau/128$.
The last inequality is Bessel's inequality applied to $\chi z$.
\subsection{The negative contribution to the second derivative}

Fix $f=f_d$ for $d\le p$. For every distinct name $j$ occurring on
$S$, take a direction with angle velocities
\[
                        v_{xi}=f_x\one_{\{i=j\}} .
\]
Thus on each common name we move both endpoints in the same direction
with amplitudes $f_x,f_y$. We also vary the internal $b$ variables
linearly, with velocities $\dot b$ to be chosen. Keep $q$ fixed.
Differentiating \eqref{cost} gives
\begin{align}
 \dot G_x&=\nabla H_x\cdot v_x+
       \frac1m\sum_{i,y}K^i_{xy}(\dot g^i_{xy}+\dot b^i_{xy}),
                                                   \label{first}\\
 \ddot G_x&\le \nabla^2 H_x[v_x,v_x]+
       \frac1m\sum_{i,y}K^i_{xy}\ddot g^i_{xy}
       +\frac{\kappa}{m}\sum_{i,y}K^i_{xy}
                       (\dot g^i_{xy}+\dot b^i_{xy})^2 .\label{second}
\end{align}
The last term bounds a variance by a second moment. On edges leaving
$V$ the derivatives of $g+b$ vanish. If all $\dot G_x=0$, then
$\ddot\Phi=\sum_{x\in V} w_x\ddot G_x$. Our aim is to make the sum
of these second derivatives over all directions negative.

First consider the first two terms on the right of \eqref{second},
which are independent of $\dot b$. Summing them over $j$ and over $x$
with weights $w_x$ gives at most
\begin{equation}\label{trace}
                   \sum_x w_x f_x^2\Delta H_x+4\E(f).
\end{equation}
Here $\Delta$ is the Euclidean Laplacian in the angles at $x$.
Each angle at $x\in S$ occurs once, and on a common name the sum of
the second derivatives of $g$ is $2(f_x-f_y)^2$. Other matches
contribute zero.

The useful term in \eqref{trace} is the Laplacian. Directly from the
cosine sums defining $H_x$ we have
\begin{equation}\label{laplace}
 \Delta H_x\le-2H_x+C_\e/m,\qquad
 |u_x\cdot\nabla H_x|\le C_\e\sqrt{H_x}.
\end{equation}
In fact each normalized sum $P_l$ of frequency $l$ satisfies
$\Delta P_l=-l^2 P_l$ and $\norm{\nabla P_l}^2\le l^2/m$.
Apply the product rule to $P_l^2$ and use $\norm{u_x}\le\pi\sqrt m$.

There is a problem if the large cost in \eqref{mass} comes mostly
from $\av e_x$. We use stationarity to recover a negative multiple
of this part of the cost as well. Multiply \eqref{station} by
$\alpha w_x f_x^2 u_{xi}$, with $0<\alpha\le1/2$, sum over $x\in S$
and $i$, and subtract this zero from \eqref{trace}. To evaluate the
edge contribution, pair the two orientations by \eqref{balance}.
Writing $u=u_{xi}$ and $v=u_{yi'}$ on a common name, use
\[
 2(u-v)(f_x^2u-f_y^2v)
      =(f_x^2+f_y^2)(u-v)^2+(f_x^2-f_y^2)(u^2-v^2).
\]
Thus the edge term subtracted is
\[
            \frac{2\alpha}{m}\sum_{x,i,y}Q^i_{xy}f_x^2g^i_{xy}
\]
up to an error bounded by $C\sqrt\tau\norm f_w^2$. Indeed, factor
$|f_x^2-f_y^2|$ and apply Cauchy--Schwarz with weights $Q^i_{xy}/m$.
The squared differences sum to $2\E(f)$ and the squared sums
$(|f_x|+|f_y|)^2$ to at most $4\norm f_w^2$. Use \eqref{family}
and boundedness of the angles.

In this sum replace $g^i_{xy}$ by $e_{xi}$ using
\[
           g^i_{xy}=e_{xi}-b^i_{xy}+\kappa^{-1}\log K^i_{xy}.
\]
The logarithm costs at most $\log(D+1)/\kappa$ per row by the entropy
bound for a distribution on at most $D+1$ points. For the other error,
antisymmetry and \eqref{moment} give
\begin{align*}
 \abs{\frac1m\sum_{x,i,y}Q^i_{xy}f_x^2 b^i_{xy}}
 &\le\frac1{2m}\sum_{x,i,y} Q^i_{xy}
               |f_x-f_y|(|f_x|+|f_y|)|b^i_{xy}|\\
 &\le C\sqrt{\E(f)}\,\norm f_w .
\end{align*}
In the last Cauchy--Schwarz estimate the moment bound is needed only
at endpoints with $f\ne0$, reversing the edge for the term with $f_y$.

Consequently, apart from an error of at most
$C(\sqrt\tau+\log(D+1)/\kappa)\norm f_w^2$ including $4\E(f)$,
the upper bound is the sum with weights $w_x f_x^2$ of
\begin{align*}
 \Delta H_x-\alpha u_x\cdot\nabla H_x-2\alpha\av e_x
 &\le -H_x-2\alpha\av e_x+C_\e(m^{-1}+\alpha^2)\\
 &\le -2\alpha\delta/3+C_\e(m^{-1}+\alpha^2).
\end{align*}
We used \eqref{laplace}, then \eqref{mass} on $S$. Choose $\alpha$
small enough that $C_\e\alpha^2\le\alpha\delta/12$ and $m$ large
enough that $C_\e/m\le\alpha\delta/12$. For sufficiently small
$\sqrt\tau+\log(D+1)/\kappa$ this leaves an upper bound
$-c_\e\norm f_w^2$. Summing over $d\le p$ gives $-c_\e U$.

\subsection{Canceling the first derivatives}\label{correct}
We now choose $\dot b$ to make each $\dot G_x$ zero while keeping
the last term in \eqref{second} small. First try
\[
                   \beta^i_{xy}=a^i_{xy}(v_{xi}+v_{yi'}).
\]
These velocities are antisymmetric, vanish on crossing edges and
satisfy $\dot g^i_{xy}+\beta^i_{xy}=2a^i_{xy}v_{xi}$. Thus taking
$\dot b=\beta$ gives $\dot G_x=0$ by \eqref{first} and \eqref{station}
where $v_x\ne0$, and directly by \eqref{first} elsewhere.

This choice has the disadvantage that $\beta$ contains the \emph{sum}
of two velocities, which can be large even when $\E(f)$ is small.
However, only its row average occurs in \eqref{first}. On the edges
internal to $S$ we can redistribute this average over all $m$ names.
For the direction indexed by $j$ put
\[
 B_j f(x)=\frac1m
       \sum_{\substack{y\in S,\ y\sim x\\ j\in I_x\cap I_y}}
                 K^j_{xy}a^j_{xy}(f_x+f_y),\qquad x\in S.
\]
This is the internal row average of $\beta$ on $S$. Solve
\begin{equation}\label{solve}
                            L_S z=B_j f .
\end{equation}
Indeed, the weighted sum of the right hand side on every component
of $S$ is zero by \eqref{balance} and antisymmetry. The kernel of
$L_S$ consists of functions constant on these components, as follows
from the energy formula. Hence a solution exists. Use $\dot b^i_{xy}=
z_x-z_y$ on \emph{every} match inside $S$, keeping $\beta$ on the
other edges. Equation~\eqref{solve} preserves the row averages and
therefore all the equalities $\dot G_x=0$.

When the squares in \eqref{second} are summed with weights $w_x$,
the mixed terms vanish. Indeed, $\dot g$ is symmetric and $\dot b$
antisymmetric under matched reversal, and \eqref{balance} applies.
Summed over $j$ with weights $Q^i_{xy}/m$, the squares of $\dot g$
contribute at most $C\E(f)$, since on common names
$|a^i_{xy}|\le2\pi$. The same bound holds for the squares of $\beta$
on the edges where we kept it, since at least one endpoint has $f=0$.
For the replaced velocities the contribution for each $j$ is
\begin{equation}\label{inverse}
             2\E_S(z)=2\sum_{\lambda_l>0}
                       \frac{|\ip{h_l}{B_j f}|^2}{\lambda_l}.
\end{equation}

The small positive eigenvalues in this expression need special care.
For arbitrary functions on $S$ we have
\begin{equation}\label{adjoint}
 \sum_j\norm{B_j f}_w^2\le\frac C m\norm f_w^2,\qquad
 \sum_j\norm{B_j^* h}_w^2\le\frac C m\E_S(h).
\end{equation}
For the first inequality apply Cauchy--Schwarz in each row, whose
$K$ weights sum to at most one on $S$. After summation this gives
at most
\[
            \frac C{m^2}\sum_{x,y\in S}\sum_{i\in I_x}
                       Q^i_{xy}(f_x^2+f_y^2)
                 \le \frac C m\norm f_w^2 .
\]
For the adjoint, reversing the edge in the term with $f_y$ gives
\[
 B_j^* h(x)=\frac1m
       \sum_{\substack{y\in S,\ y\sim x\\j\in I_x\cap I_y}}
                  K^j_{xy}a^j_{xy}(h_x-h_y).
\]
The same calculation, keeping $(h_x-h_y)^2$ together, gives the
second inequality in \eqref{adjoint}.

Sum \eqref{inverse} over $j$ and $f=f_d$, $d\le p$. For
$\lambda_l>\eta$ use $1/\lambda_l\le1/\eta$ and Bessel's inequality
in $l$, then the first bound of \eqref{adjoint}. This costs at most
$CU/(m\eta)$. For each $0<\lambda_l\le\eta$ sum first in $d$. By
\eqref{family} and the second bound of \eqref{adjoint},
\[
 \sum_j\sum_{d\le p}|\ip{h_l}{B_j f_d}|^2
       \le\sum_j\norm{B_j^*h_l}_w^2\le C\lambda_l/m .
\]
The factor $\lambda_l$ cancels the denominator. There are at most
$p\le64U$ such eigenvalues. Including the other squares and restoring
the factor $\kappa$, the full contribution of the last term of
\eqref{second} is at most
\[
 C\kappa\left(\tau+\frac{1}{m\tau}\right)U
           \le C\left(a_\e+\frac1{B_\e a_\e}\right)U.
\]

\step{Choice of constants and conclusion}
The margin $c_\e$ above can be fixed as a sufficiently small absolute
multiple of $\alpha\delta$ before choosing the three parameters.
First choose $a_\e$ small enough that $Ca_\e<c_\e/4$. Next take
$A_\e$ large enough for the bounds on $\sqrt\tau$ and
$\log(D+1)/\kappa$, and for $De^{-\kappa}\le\tau/100$. For the last
bound, $D\le e^{\kappa/2}$ when $A_\e\ge2$ and
$\kappa e^{-\kappa/2}\le C/\kappa$. Finally increase $B_\e$ to meet
the lower bound on $m$ and to give $C/(B_\e a_\e)<c_\e/4$.
All the required bounds are polynomial in $\e^{-1}$.

The sum of the second derivatives of $\Phi$ over the constructed
directions is now at most $-c_\e U/2<0$. At a minimum each of these
derivatives must be nonnegative. This contradiction forces $q=s$,
proving Lemma~\ref{descent}.\hfill$\square$

\bigskip
\noindent G\'abor Elek, Alfr\'ed R\'enyi Institute of Mathematics, Budapest, Hungary.\\
\texttt{elek.gabor.math[at]gmail.com}

\medskip
\noindent \'Ad\'am Tim\'ar, Division of Mathematics, The Science Institute,
University of Iceland, Reykjavik, Iceland and Alfr\'ed R\'enyi Institute of
Mathematics, Budapest, Hungary.\\
\texttt{madaramit[at]gmail.com}
\end{document}